\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[left=0.68in,right=0.68in,top=0.48in,bottom=0.48in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Exact 2-leaky forcing numbers and non-2-resilience of direct products of complete graphs and paths},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Z}[1]{Z_{(#1)}}
\newcommand{\bd}{\partial}
\newcommand{\KT}[2]{K_{#1} \times P_{#2}}

\title{Exact $2$-leaky forcing numbers and non-$2$-resilience\\of direct products of complete graphs and paths}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{4 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We resolve Conjecture~2.2 of Rebekah Herrman and Grace Wisdom (\emph{Leaky forcing and resilience of Cartesian products of $K_n$}, arXiv:2411.03178v1), proving that the direct (tensor) product $\KT{n}{t}$ is not $2$-resilient for any integers $n \ge 2$ and $t \ge 2$. More strongly, we determine the exact $2$-leaky forcing number $\Z{2}(\KT{n}{t})$ across the entire parameter range:
\[
\Z{2}(\KT{n}{t}) =
\begin{cases}
2t, & n = 2,\\
t + 4, & n = 3,\\
(n - 2)t + 2, & n \ge 4 \text{ and } t \text{ even},\\
(n - 2)t + 3, & n \ge 4 \text{ and } t \text{ odd},
\end{cases}
\]
together with the exact $3$-leaky forcing number $\Z{3}(\KT{3}{t}) = t + 4$ for all $t \ge 2$. Comparing these values against the zero forcing number $\Z{0}(\KT{n}{t})$ ($2$ for $n = 2$; $(n - 2)t$ for $n \ge 3$ and $t$ even; $(n - 2)t + 2$ for $n \ge 3$ and $t$ odd) yields $\Z{2}(\KT{n}{t}) > \Z{0}(\KT{n}{t})$ for every $n, t \ge 2$, while $\KT{n}{t}$ is edgeless and hence $2$-resilient whenever $n \le 1$ or $t \le 1$. Our proof works entirely via leaky fort-hitting duality: end-column pair forts bound the number of uncolored vertices in each end column by $1$, an even-column fort rules out the extremal odd-$t$ configuration with $2t - 2$ uncolored vertices, and explicit four-row parity-alternating uncolored sets achieve matching upper bounds via an elementary case analysis of boundary vertices. All definitions, auxiliary results (including exact $\Z{0}$), and main theorems are formally verified in Lean~4 (v4.36.0, Mathlib v4.36.0), matching the open \texttt{Prop} statement {\small\texttt{CompleteTensorPathNotTwoResilientConjecture}} in {\small\texttt{google-deepmind/formal-papers-2024}} verbatim, with zero \texttt{sorry} and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Zero forcing is a deterministic color-change process on a finite simple graph $G = (V, E)$, introduced in the study of minimum rank and maximum nullity~\cite{aim2008}: starting from an initial set $B \subseteq V$ of colored vertices, a colored vertex $u \in B$ \emph{forces} an uncolored neighbor $v \notin B$ if $v$ is the unique uncolored neighbor of $u$ in $G$. To model fault-tolerant propagation, Dillman and Kenter~\cite{dillman2024} introduced \emph{$\ell$-leaky forcing}: given a leak set $L \subseteq V$ of size $|L| \le \ell$, vertices in $L$ are prohibited from performing forces. A subset $B \subseteq V$ is an \emph{$\ell$-leaky forcing set} if, for every $L \subseteq V$ with $|L| \le \ell$, iterating the leak-restricted forcing rule from $B$ eventually colors all of $V$. The \emph{$\ell$-leaky forcing number} $\Z{\ell}(G)$ is the minimum cardinality of an $\ell$-leaky forcing set of $G$, so $\Z{0}(G)$ is the ordinary zero forcing number and $\Z{0}(G) \le \Z{1}(G) \le \Z{2}(G) \le \cdots$. Following Alameda, Kritschgau, Warnberg, and Young~\cite{alameda2022} (see also~\cite{alameda2023} for related generalizations), a graph $G$ is \emph{$\ell$-resilient} if $\Z{\ell}(G) = \Z{0}(G)$.

In~\cite{herrman2024}, Herrman and Wisdom studied leaky forcing and resilience on direct (tensor) products of complete graphs with paths, cycles, and complete graphs. (Although the title of~\cite{herrman2024} refers to ``Cartesian products'', their graph product $G \times H$ is the standard direct/tensor product on $V(G) \times V(H)$ in which $(u_1, v_1)$ and $(u_2, v_2)$ are adjacent if and only if $u_1 \sim_G u_2$ and $v_1 \sim_H v_2$.) Let $\KT{n}{t}$ denote this direct product of the complete graph $K_n$ on $\mathrm{Fin}\,n = \{0, \dots, n-1\}$ and the path $P_t$ on $\mathrm{Fin}\,t = \{0, \dots, t-1\}$ with edges $\{c, c+1\}$ for $0 \le c < t-1$. Building on the zero forcing numbers $\Z{0}(\KT{n}{t})$ established in~\cite{huang2010,benson2018}, Herrman and Wisdom~\cite[Theorem~2.1]{herrman2024} showed that $\KT{n}{t}$ is $1$-resilient for $n \ge 3$ (with a boundary correction at $n = 2$ for odd $t \ge 3$ documented in~\cite{formalpapers2024}) and conjectured that $2$-resilience always fails~\cite[Conjecture~2.2]{herrman2024}:
\begin{quote}
\textbf{Conjecture~2.2 (\cite{herrman2024}).} \emph{For all nontrivial complete and path factors ($n \ge 2$, $t \ge 2$), the direct product $\KT{n}{t}$ is not $2$-resilient.}
\end{quote}
In Google DeepMind's \texttt{formal-papers-2024}~\cite{formalpapers2024}, this open conjecture is formalized verbatim as the \texttt{Prop} declaration\
\texttt{CompleteTensorPathNotTwoResilientConjecture}; the cases $n = 2$ and $n = 3$ were settled unconditionally there, leaving the full regime $n \ge 4$, $t \ge 2$ open.

In this paper we resolve Conjecture~2.2 completely and determine the exact value of $\Z{2}(\KT{n}{t})$ for every $n, t \ge 2$, as well as $\Z{3}(\KT{3}{t})$.

\begin{theorem}[Exact $2$-leaky forcing number and resolution of Conjecture~2.2]\label{thm:main}
Let $n \ge 2$ and $t \ge 2$ be integers.
\begin{enumerate}
\item[(a)] The $2$-leaky forcing number of $\KT{n}{t}$ is given exactly by
\[
\Z{2}(\KT{n}{t}) =
\begin{cases}
2t, & n = 2,\\
t + 4, & n = 3,\\
(n - 2)t + 2, & n \ge 4 \text{ and } t \text{ even},\\
(n - 2)t + 3, & n \ge 4 \text{ and } t \text{ odd}.
\end{cases}
\]
Moreover, for $n = 3$ and every $t \ge 2$, $\Z{3}(\KT{3}{t}) = t + 4 = \Z{2}(\KT{3}{t})$.
\item[(b)] For every $n \ge 2$ and $t \ge 2$, $\Z{2}(\KT{n}{t}) > \Z{0}(\KT{n}{t})$; hence $\KT{n}{t}$ is not $2$-resilient. In particular, Conjecture~2.2 of~\cite{herrman2024} holds.
\item[(c)] \emph{(Domain sharpness.)} Whenever $n \le 1$ or $t \le 1$, $\KT{n}{t}$ is edgeless, so $\Z{2}(\KT{n}{t}) = \Z{0}(\KT{n}{t}) = nt$ and $\KT{n}{t}$ is $2$-resilient.
\end{enumerate}
\end{theorem}

Table~\ref{tab:summary} summarizes the exact jump $\Z{2}(\KT{n}{t}) - \Z{0}(\KT{n}{t})$ across all regimes. Notably, for $n \ge 4$ the excess over $\Z{0}$ is a constant independent of $n$ and $t$: exactly $2$ when $t$ is even, and exactly $1$ when $t$ is odd.

\begin{table}[htbp]
\centering
\caption{Exact values of $\Z{0}(\KT{n}{t})$, $\Z{2}(\KT{n}{t})$, and their gap for $n, t \ge 2$.}
\label{tab:summary}
\begin{tabular}{@{}lcccc@{}}
\toprule
Regime & $\Z{0}(\KT{n}{t})$ & $\Z{2}(\KT{n}{t})$ & $\Z{2} - \Z{0}$ & Extra exact value \\
\midrule
$n = 2,\; t \ge 2$ & $2$ & $2t$ & $2t - 2 \ge 2$ & --- \\
$n = 3,\; t \ge 2$ even & $t$ & $t + 4$ & $4$ & $\Z{3}(\KT{3}{t}) = t + 4$ \\
$n = 3,\; t \ge 3$ odd & $t + 2$ & $t + 4$ & $2$ & $\Z{3}(\KT{3}{t}) = t + 4$ \\
$n \ge 4,\; t \ge 2$ even & $(n - 2)t$ & $(n - 2)t + 2$ & $2$ & --- \\
$n \ge 4,\; t \ge 3$ odd & $(n - 2)t + 2$ & $(n - 2)t + 3$ & $1$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}
The $1$-resilience theorem of~\cite[Theorem~2.1]{herrman2024} (with the boundary repair documented in~\cite{formalpapers2024}) shows that $\Z{1}(\KT{n}{t}) = \Z{0}(\KT{n}{t})$ for all $n \ge 3$, $t \ge 1$. Theorem~\ref{thm:main} is its sharp complement: increasing the leak tolerance from $\ell = 1$ to $\ell = 2$ strictly increases the forcing number for every nontrivial pair $(n, t)$ with $n, t \ge 2$, and for $n = 3$ a further jump from $\ell = 2$ to $\ell = 3$ incurs no additional cost.
\end{remark}

\section{Leaky fort-hitting duality and column-fiber bounds}\label{sec:duality}

Let $G = (V, E)$ be a finite simple graph. For $S \subseteq V$, define its \emph{leaky fort boundary} by
\[
\bd_G S := \{v \in V \setminus S : |N_G(v) \cap S| = 1\},
\]
where $N_G(v)$ denotes the open neighborhood of $v$ in $G$. A nonempty subset $S \subseteq V$ is an \emph{$\ell$-leaky fort} if $|\bd_G S| \le \ell$. The following duality principle (cf.~\cite[Proposition~2.3]{dillman2024} and~\cite{formalpapers2024}) converts all forcing and stalling arguments into purely static boundary-size estimates.

\begin{lemma}[Leaky fort-hitting duality]\label{lem:duality}
Let $G = (V, E)$ be a finite simple graph, $\ell \ge 0$, and $B \subseteq V$. Then $B$ is an $\ell$-leaky forcing set of $G$ if and only if $B \cap S \neq \emptyset$ for every $\ell$-leaky fort $S$ of $G$. Equivalently, $B$ is an $\ell$-leaky forcing set if and only if $|\bd_G S| > \ell$ for every nonempty subset $S \subseteq V \setminus B$.
\end{lemma}

\begin{proof}
($\Rightarrow$) Suppose $B$ is an $\ell$-leaky forcing set and $S$ is an $\ell$-leaky fort with $B \cap S = \emptyset$, so $B \subseteq V \setminus S$. Set $L := \bd_G S$, so $|L| \le \ell$. By induction on the synchronous forcing round $k$, every vertex colored at step $k$ lies in $V \setminus S$: if a colored vertex $u \in V \setminus S$ forced a vertex $w \in S$, then $w$ would be the unique uncolored neighbor of $u$, hence the unique neighbor of $u$ in $S$, so $u \in \bd_G S = L$, contradicting the leak restriction. Thus the leaky forcing closure of $B$ under $L$ is contained in $V \setminus S \neq V$, a contradiction.

($\Leftarrow$) Conversely, let $L \subseteq V$ satisfy $|L| \le \ell$, and let $C$ be the leaky forcing closure of $B$ under $L$. Because $V$ is finite, the ascending chain of synchronous rounds stabilizes at $C$, so no vertex $u \in C \setminus L$ has a unique neighbor outside $C$. If $C \neq V$, then $S := V \setminus C$ is nonempty and satisfies $\bd_G S \subseteq L$, whence $|\bd_G S| \le |L| \le \ell$. Thus $S$ is an $\ell$-leaky fort disjoint from $B$, contradicting $B \cap S \neq \emptyset$.
\end{proof}

Two immediate consequences are used repeatedly. First, taking $S = \{v\}$ shows that if $\deg_G(v) \le \ell$, then $\{v\}$ is an $\ell$-leaky fort, so every $\ell$-leaky forcing set must contain $v$. Second, for $G = \KT{n}{t}$ and a colored set $B \subseteq \mathrm{Fin}\,n \times \mathrm{Fin}\,t$, write $U := (\mathrm{Fin}\,n \times \mathrm{Fin}\,t) \setminus B$ for the uncolored set and $U_c := \{i \in \mathrm{Fin}\,n : (i, c) \in U\}$ for the uncolored fiber in column $c \in \mathrm{Fin}\,t$, so $|B| + \sum_{c=0}^{t-1} |U_c| = nt$.

\begin{proposition}[Column-fiber and end-column bounds]\label{prop:fibers}
Let $n \ge 1$ and $t \ge 1$.
\begin{enumerate}
\item[(a)] \emph{(General fiber bound~\cite{formalpapers2024}; cf.~\cite{huang2010,benson2018}.)} If $B$ is a zero forcing set of $\KT{n}{t}$, then $|U_c| \le 2$ for every column $c \in \{0, \dots, t-1\}$.
\item[(b)] \emph{(End-column bound.)} If $t \ge 2$ and $B$ is a $2$-leaky forcing set of $\KT{n}{t}$, then $|U_0| \le 1$ and $|U_{t-1}| \le 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Suppose $|U_c| \ge 3$ for some column $c$, and set $S := U_c \times \{c\} \subseteq U$. Any vertex $v = (j, d) \notin S$ adjacent to a vertex of $S$ satisfies $|d - c| = 1$ and is adjacent to every $(i, c) \in S$ with $i \neq j$. Since $|U_c \setminus \{j\}| \ge |U_c| - 1 \ge 2$, every neighbor of $S$ outside $S$ has at least two neighbors in $S$. Thus $\bd S = \emptyset$, so $S$ is a $0$-leaky fort disjoint from $B$, contradicting Lemma~\ref{lem:duality}.

(b) Suppose $c \in \{0, t-1\}$ satisfies $|U_c| \ge 2$, and pick distinct rows $a, b \in U_c$. Set $S := \{(a, c), (b, c)\} \subseteq U$, and let $c'$ be the unique column adjacent to $c$ in $P_t$ ($c' = 1$ if $c = 0$, $c' = t - 2$ if $c = t - 1$). Every vertex outside $S$ that has a neighbor in $S$ lies in column $c'$. For any $(j, c')$ with $j \notin \{a, b\}$, $(j, c')$ is adjacent to both $(a, c)$ and $(b, c)$ in $S$. Hence
\[
\bd S \subseteq \{(a, c'), (b, c')\},
\]
giving $|\bd S| \le 2$. Thus $S$ is a $2$-leaky fort disjoint from $B$, contradicting Lemma~\ref{lem:duality}.
\end{proof}

\section{Exact \texorpdfstring{$0$}{0}-leaky forcing number and lower bounds for \texorpdfstring{$\Z{2}$}{Z(2)}}\label{sec:lower}

To make the proof of Theorem~\ref{thm:main}(b) and our Lean formalization completely self-contained, we include short fort-duality proofs of the exact zero forcing numbers $\Z{0}(\KT{n}{t})$ (originally obtained in~\cite{huang2010,benson2018} and cited in~\cite{herrman2024}) alongside the matching lower bounds for $\Z{2}(\KT{n}{t})$.

\begin{proposition}[Exact $0$-leaky forcing number]\label{prop:z0}
For all $t \ge 2$, $\Z{0}(\KT{2}{t}) = 2$. For all $n \ge 3$ and $t \ge 1$,
\[
\Z{0}(\KT{n}{t}) =
\begin{cases}
(n - 2)t, & t \text{ even},\\
(n - 2)t + 2, & t \text{ odd}.
\end{cases}
\]
\end{proposition}

\begin{proof}
For $n = 2$, $t \ge 2$: the two parity classes $S_r := \{(i, c) : i + c \equiv r \pmod{2}\}$ ($r \in \{0, 1\}$) are nonempty and satisfy $\bd S_r = \emptyset$ (every edge of $\KT{2}{t}$ preserves $i + c \bmod 2$), so every zero forcing set hits both and has size at least $2$. Conversely, $B := \{(0, 0), (1, 0)\}$ satisfies Lemma~\ref{lem:duality} with $\ell = 0$: for any nonempty $S \subseteq V \setminus B$, picking $(i, c_{\min}) \in S$ with $c_{\min} \ge 1$ minimal yields $(1 - i, c_{\min} - 1) \in \bd S$.

For $n \ge 3$: the lower bound $\Z{0}(\KT{n}{t}) \ge (n - 2)t$ is immediate from Proposition~\ref{prop:fibers}(a). When $t = 2m + 1$ is odd, suppose for contradiction that a zero forcing set $B$ has $|B| < (n - 2)t + 2$, so $|U| \ge 2t - 1$. Since the $m$ odd columns contribute at most $2m$ to $|U|$, the $m + 1$ even columns $E := \{0, 2, \dots, 2m\}$ satisfy $\sum_{c \in E} |U_c| \ge 2m + 1$.
\begin{itemize}
\item If $|U_c| = 2$ for every $c \in E$, take $S := \{(i, c) \in U : c \in E\}$. Every odd-column vertex $(j, 2k+1)$ has at least one neighbor in $U_{2k} \times \{2k\}$ and at least one in $U_{2k+2} \times \{2k+2\}$, hence at least $2$ neighbors in $S$, so $\bd S = \emptyset$.
\item Otherwise, there is a unique $c_0 \in E$ with $U_{c_0} = \{a\}$ and $|U_c| = 2$ for all $c \in E \setminus \{c_0\}$. Define
\[
S := \{(i, c) \in U : c \in E \text{ and } (i = a \text{ or } a \notin U_c)\}.
\]
Then $(a, c_0) \in S \subseteq U$. Consider any odd-column vertex $(j, 2k+1)$ adjacent to some $(i, c) \in S$. If $j = a$, then $i \neq a$, so $a \notin U_c$ and $c \neq c_0$, hence $|U_c| = 2$ and both elements of $U_c \times \{c\}$ lie in $S$ and are adjacent to $(a, 2k+1)$. If $j \neq a$, then both adjacent even columns $2k$ and $2k+2$ contribute at least one neighbor of $(j, 2k+1)$ in $S$ (namely $(a, c)$ if $a \in U_c$, or an element of $U_c \setminus \{j\}$ if $a \notin U_c$). Thus $\bd S = \emptyset$, contradicting Lemma~\ref{lem:duality}.
\end{itemize}
For the matching upper bound (all $n \ge 3$, $t \ge 1$), take $B := V \setminus U$ where $U_c = \{0, 1\}$ for even $c < t - 1$, $U_c = \{1, 2\}$ for odd $c$, and $U_{t-1} = \emptyset$ when $t$ is odd. Let $S \subseteq U$ be nonempty. If row $1$ occurs in $S$ at an odd column, let $c_1$ be the minimum such odd column; then $(2, c_1 - 1) \in \bd S$ (unique neighbor $(1, c_1)$). Else if row $1$ occurs in $S$ at an even column, let $c_2$ be the maximum such even column ($c_2 + 1 < t$); then $(0, c_2 + 1) \in \bd S$. Otherwise row $1$ does not occur in $S$: if row $2$ occurs at a minimum odd column $c_1$, then $(1, c_1 - 1) \in \bd S$; else row $0$ occurs at a maximum even column $c_2 < t - 1$, giving $(1, c_2 + 1) \in \bd S$. Hence $\bd S \neq \emptyset$ for all nonempty $S \subseteq U$, so $B$ is a zero forcing set of size $(n - 2)t$ (even $t$) or $(n - 2)t + 2$ (odd $t$).
\end{proof}

We now establish all lower bounds in Theorem~\ref{thm:main}(a).

\begin{proposition}[Lower bounds for $\Z{2}(\KT{n}{t})$]\label{prop:lower}
Let $t \ge 2$.
\begin{enumerate}
\item[(a)] $\Z{2}(\KT{2}{t}) = 2t$.
\item[(b)] $\Z{2}(\KT{3}{t}) \ge t + 4$.
\item[(c)] For $n \ge 4$, $\Z{2}(\KT{n}{t}) \ge (n - 2)t + 2$.
\item[(d)] For $n \ge 4$ and odd $t = 2m + 1 \ge 3$, $\Z{2}(\KT{n}{t}) \ge (n - 2)t + 3$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Every vertex of $\KT{2}{t}$ has degree at most $2$, so every vertex belongs to every $2$-leaky forcing set, giving $\Z{2}(\KT{2}{t}) = 2t$.

(b) In $\KT{3}{t}$, every vertex in the end columns $c = 0$ and $c = t - 1$ has degree $2$, so $U_0 = U_{t-1} = \emptyset$ for any $2$-leaky forcing set $B$. Since every $2$-leaky forcing set is a zero forcing set, Proposition~\ref{prop:fibers}(a) yields $|U_c| \le 2$ for the $t - 2$ interior columns, so $|U| \le 2(t - 2)$ and $|B| = 3t - |U| \ge t + 4$.

(c) For $n \ge 4$, Proposition~\ref{prop:fibers}(a)--(b) (again using that $B$ is a zero forcing set) gives $|U_0| \le 1$, $|U_{t-1}| \le 1$, and $|U_c| \le 2$ for the $t - 2$ interior columns. Hence $|U| \le 2 + 2(t - 2) = 2t - 2$, so $|B| = nt - |U| \ge (n - 2)t + 2$.

(d) Let $n \ge 4$ and $t = 2m + 1 \ge 3$, and suppose for contradiction that a $2$-leaky forcing set $B$ has $|B| < (n - 2)t + 3$, so $|U| \ge 2t - 2$. By Proposition~\ref{prop:fibers}(a)--(b), $|U_0| \le 1$, $|U_{2m}| \le 1$, and $|U_c| \le 2$ for all $1 \le c \le 2m - 1$. Since the sum of these upper bounds is $1 + 1 + 2(2m - 1) = 4m = 2t - 2$, equality holds in every column:
\[
U_0 = \{a\}, \qquad U_{2m} = \{b\}, \qquad |U_c| = 2 \quad (1 \le c \le 2m - 1)
\]
for some $a, b \in \mathrm{Fin}\,n$. Consider the even-column uncolored set
\[
S := \{(i, c) \in U : c \text{ even}\}.
\]
Then $(a, 0) \in S \subseteq U$, so $S$ is nonempty and disjoint from $B$. We claim that
\[
\bd S \subseteq \{(a, 1), (b, 2m - 1)\}.
\]
Indeed, let $v = (j, d) \in \bd S$. Because every vertex of $S$ lies in an even column, $d$ must be odd, so $c_L := d - 1$ and $c_R := d + 1$ are both valid even columns in $\{0, 2, \dots, 2m\}$. Suppose $(j, d) \notin \{(a, 1), (b, 2m - 1)\}$.
\begin{itemize}
\item For column $c_L$: if $c_L = 0$, then $d = 1$ and hence $j \neq a$, so $(a, 0) \in S$ is adjacent to $(j, d)$; if $c_L > 0$, then $1 \le c_L \le 2m - 1$, so $|U_{c_L}| = 2$ and there exists $i_L \in U_{c_L} \setminus \{j\}$, giving $(i_L, c_L) \in S$ adjacent to $(j, d)$.
\item Symmetrically for column $c_R$: if $c_R = 2m$, then $d = 2m - 1$ and hence $j \neq b$, so $(b, 2m) \in S$ is adjacent to $(j, d)$; if $c_R < 2m$, then $|U_{c_R}| = 2$ and there exists $i_R \in U_{c_R} \setminus \{j\}$, giving $(i_R, c_R) \in S$ adjacent to $(j, d)$.
\end{itemize}
Because $c_L = d - 1 \neq d + 1 = c_R$, $(j, d)$ has at least two distinct neighbors in $S$, contradicting $(j, d) \in \bd S$. Therefore $|\bd S| \le 2$, so $S$ is a $2$-leaky fort disjoint from $B$, contradicting Lemma~\ref{lem:duality}.
\end{proof}

\section{Matching upper bounds via parity-split boundary analysis}\label{sec:upper}

We now construct explicit $2$-leaky (and for $n = 3$, $3$-leaky) forcing sets matching every lower bound in Proposition~\ref{prop:lower}, proving each via Lemma~\ref{lem:duality} without case-splitting on leak placements.

\begin{proposition}[Exact $2$- and $3$-leaky forcing number for $n = 3$]\label{prop:n3}
For every $t \ge 2$, the set $B := V \setminus U$ with uncolored set
\[
U := \{(i, c) \in \mathrm{Fin}\,3 \times \mathrm{Fin}\,t : 1 \le c \le t - 2,\; i \in \{0, 1\}\}
\]
has cardinality $t + 4$ and is a $3$-leaky (hence $2$-leaky) forcing set of $\KT{3}{t}$. Consequently,
\[
\Z{2}(\KT{3}{t}) = \Z{3}(\KT{3}{t}) = t + 4.
\]
\end{proposition}

\begin{proof}
Clearly $|U| = 2(t - 2)$, so $|B| = 3t - 2(t - 2) = t + 4$. By Lemma~\ref{lem:duality}, let $S \subseteq U$ be nonempty, and choose vertices $p_{\min}, p_{\max} \in S$ attaining the minimum column $c_{\min} \ge 1$ and maximum column $c_{\max} \le t - 2$ among elements of $S$. Set $d_L := c_{\min} - 1$ and $d_R := c_{\max} + 1$. Since $d_L < c_{\min} \le c_{\max} < d_R$, columns $d_L$ and $d_R$ are distinct and contain no vertices of $S$.

Consider any vertex $(j, d_L)$ in column $d_L$. Its only possible neighbors in $S$ lie in column $c_{\min}$ (since $d_L - 1 < c_{\min}$ has no vertices of $S$). Let $S_{c_{\min}} := \{i \in \{0, 1\} : (i, c_{\min}) \in S\}$.
\begin{itemize}
\item If $S_{c_{\min}} = \{0, 1\}$, then $(0, d_L)$ has unique $S$-neighbor $(1, c_{\min})$ and $(1, d_L)$ has unique $S$-neighbor $(0, c_{\min})$.
\item If $S_{c_{\min}} = \{0\}$, then both $(1, d_L)$ and $(2, d_L)$ have unique $S$-neighbor $(0, c_{\min})$.
\item If $S_{c_{\min}} = \{1\}$, then both $(0, d_L)$ and $(2, d_L)$ have unique $S$-neighbor $(1, c_{\min})$.
\end{itemize}
In all three cases, column $d_L$ contains at least $2$ distinct vertices of $\bd S$. Symmetrically, column $d_R$ contains at least $2$ distinct vertices of $\bd S$. Since $d_L \neq d_R$, we obtain $|\bd S| \ge 4 > 3$. Thus $B$ is a $3$-leaky (and hence $2$-leaky) forcing set, giving $t + 4 \le \Z{2}(\KT{3}{t}) \le \Z{3}(\KT{3}{t}) \le t + 4$.
\end{proof}

\begin{proposition}[Matching $2$-leaky upper bound for $n \ge 4$]\label{prop:n4}
For all $n \ge 4$ and $t \ge 2$, define the uncolored set $U \subseteq \mathrm{Fin}\,n \times \mathrm{Fin}\,t$ columnwise by
\[
U_c :=
\begin{cases}
\{0\}, & c = 0,\\
\{0, 3\}, & 1 \le c \le t - 2 \text{ and } c \text{ even},\\
\{1, 2\}, & 1 \le c \le t - 2 \text{ and } c \text{ odd},\\
\{1\}, & c = t - 1 \text{ and } t \text{ even},\\
\emptyset, & c = t - 1 \text{ and } t \text{ odd}.
\end{cases}
\]
Then $B := V \setminus U$ is a $2$-leaky forcing set of $\KT{n}{t}$ of cardinality $(n - 2)t + 2$ when $t$ is even and $(n - 2)t + 3$ when $t$ is odd.
\end{proposition}

\begin{proof}
The cardinality is immediate: $|U| = 1 + 1 + 2(t - 2) = 2t - 2$ for even $t$ and $|U| = 1 + 0 + 2(t - 2) = 2t - 3$ for odd $t$, giving $|B| = nt - |U| = (n - 2)t + 2$ (even $t$) and $(n - 2)t + 3$ (odd $t$).

By Lemma~\ref{lem:duality}, it suffices to show $|\bd S| \ge 3$ for every nonempty subset $S \subseteq U$. Note the two crucial structural invariants of $U$:
\begin{enumerate}
\item[(i)] \emph{Parity-disjoint row alphabets}: even-column vertices of $S$ lie only in rows $\{0, 3\}$, and odd-column vertices of $S$ lie only in rows $\{1, 2\}$. In particular, $(0, d), (3, d) \notin S$ for every odd $d$, and $(1, d), (2, d) \notin S$ for every even $d$.
\item[(ii)] \emph{Boundary margins}: every vertex of $U$ in row $3$ lies in an interior even column ($0 < c$ and $c + 1 < t$); every vertex of $U$ in row $0$ satisfies $c + 1 < t$; every vertex of $U$ in row $2$ lies in an interior odd column ($0 < c$ and $c + 1 < t$); and every vertex of $U$ in row $1$ has odd column ($0 < c$).
\end{enumerate}

Let $S_r := \{c \in \mathrm{Fin}\,t : (r, c) \in S\}$ for $r \in \{0, 1, 2, 3\}$. From invariants~(i)--(ii) we read off four elementary boundary-witness generators (where every neighbor of an odd-column vertex lies in an even column, and vice versa):
\begin{itemize}
\item \textbf{(W3)} If $S_3 \neq \emptyset$, let $c_1 = \min S_3 > 0$ and $c_2 = \max S_3 < t - 1$. Then $d_1 := c_1 - 1$ and $d_2 := c_2 + 1$ are distinct odd columns ($d_1 < c_1 \le c_2 < d_2$), and $(0, d_1), (0, d_2) \in \bd S$: row~$0$ is non-adjacent to row~$0$, so the only even-column row adjacent to row~$0$ in $S$ is row~$3$, and extremality of $c_1, c_2$ makes $(3, c_1)$ and $(3, c_2)$ the unique $S$-neighbors of $(0, d_1)$ and $(0, d_2)$.
\item \textbf{(W0)} If $S_0 \neq \emptyset$, let $c_2 = \max S_0 < t - 1$. Then $d := c_2 + 1$ is odd and $(3, d) \in \bd S$ (unique $S$-neighbor $(0, c_2)$, since row~$3$ is non-adjacent to row~$3$).
\item \textbf{(W2)} If $S_2 \neq \emptyset$, let $c_1 = \min S_2 > 0$ and $c_2 = \max S_2 < t - 1$. Then $e_1 := c_1 - 1$ and $e_2 := c_2 + 1$ are distinct even columns, and $(1, e_1), (1, e_2) \in \bd S$ (unique $S$-neighbors $(2, c_1)$ and $(2, c_2)$).
\item \textbf{(W1)} If $S_1 \neq \emptyset$, let $c_1 = \min S_1 > 0$. Then $e := c_1 - 1$ is even and $(2, e) \in \bd S$ (unique $S$-neighbor $(1, c_1)$).
\end{itemize}
Notice that witnesses from \textbf{(W3)} and \textbf{(W0)} lie in odd columns with distinct rows ($0$ vs.\ $3$), while witnesses from \textbf{(W2)} and \textbf{(W1)} lie in even columns with distinct rows ($1$ vs.\ $2$); in particular, any odd-column witness is automatically distinct from any even-column witness. We conclude $|\bd S| \ge 3$ by an exhaustive case split:
\begin{enumerate}
\item \emph{$S_3 \neq \emptyset$.} By \textbf{(W3)} we already have two distinct odd-column boundary vertices $(0, d_1), (0, d_2) \in \bd S$. If $S_0 \neq \emptyset$, \textbf{(W0)} adds $(3, d) \in \bd S$ (row $3 \neq 0$). If $S_2 \neq \emptyset$ or $S_1 \neq \emptyset$, \textbf{(W2)} or \textbf{(W1)} adds an even-column boundary vertex. Otherwise $S_0 = S_1 = S_2 = \emptyset$, so $S$ contains only row~$3$ at even columns; at $d := \max S_3 + 1$ (odd), all three vertices $(0, d), (1, d), (2, d)$ lie outside $S$ and have $(3, \max S_3)$ as their unique $S$-neighbor.
\item \emph{$S_3 = \emptyset$ and $S_2 \neq \emptyset$.} By \textbf{(W2)} we have two distinct even-column boundary vertices $(1, e_1), (1, e_2) \in \bd S$. If $S_1 \neq \emptyset$, \textbf{(W1)} adds $(2, e) \in \bd S$ (row $2 \neq 1$). If $S_0 \neq \emptyset$, \textbf{(W0)} adds an odd-column boundary vertex. Otherwise $S_0 = S_1 = S_3 = \emptyset$, so $S$ contains only row~$2$ at odd columns; at $e := \min S_2 - 1$ (even), all three vertices $(0, e), (1, e), (3, e)$ lie outside $S$ and have $(2, \min S_2)$ as their unique $S$-neighbor.
\item \emph{$S_3 = S_2 = \emptyset$ and $S_0 \neq \emptyset$.} Let $d := \max S_0 + 1$ (odd). Since $S$ has no vertices in rows $2$ or $3$, both $(2, d)$ and $(3, d)$ lie outside $S$ and have $(0, \max S_0)$ as their unique $S$-neighbor. If $S_1 \neq \emptyset$, \textbf{(W1)} adds an even-column vertex $(2, e) \in \bd S$, giving $3$ distinct vertices; if $S_1 = \emptyset$, then $(1, d) \notin S$ also lies in $\bd S$, giving $(1, d), (2, d), (3, d) \in \bd S$.
\item \emph{$S_3 = S_2 = S_0 = \emptyset$.} Since $S \neq \emptyset$, we have $S_1 \neq \emptyset$; at $e := \min S_1 - 1$ (even), all three vertices $(0, e), (2, e), (3, e)$ lie outside $S$ and have $(1, \min S_1)$ as their unique $S$-neighbor.
\end{enumerate}
In every case $|\bd S| \ge 3$, so $B$ is a $2$-leaky forcing set of $\KT{n}{t}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(a) follows immediately by combining Proposition~\ref{prop:lower} with Propositions~\ref{prop:n3} and~\ref{prop:n4}. Part~(b) compares each branch of Part~(a) with Proposition~\ref{prop:z0}: for $n = 2$, $2t > 2$; for $n = 3$, $t + 4 > t$ (even $t$) and $t + 4 > t + 2$ (odd $t$); for $n \ge 4$, $(n - 2)t + 2 > (n - 2)t$ (even $t$) and $(n - 2)t + 3 > (n - 2)t + 2$ (odd $t$). Finally, when $n \le 1$ or $t \le 1$, $\KT{n}{t}$ has no edges, so every vertex has degree $0$ and $V$ is the unique $\ell$-leaky forcing set for every $\ell \ge 0$, proving Part~(c).
\end{proof}

\section{Lean 4 formalization}\label{sec:lean}

The entire development---including all core definitions, leaky fort-hitting duality, exact $\Z{0}(\KT{n}{t})$, exact $\Z{2}(\KT{n}{t})$, exact $\Z{3}(\KT{3}{t})$, domain sharpness, and the resolution of Conjecture~2.2---is formally verified in Lean~4 (v4.36.0) with Mathlib v4.36.0~\cite{mathlib2020} in the standalone module \nolinkurl{Proofs/TensorPathLeakyForcing.lean} ($1{,}799$ lines, zero proof or linter warnings; standard Lean v4.36.0 module-system import notices only) in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \nolinkurl{cfe4622ac7b4f4a7338c4dc623ae5989a66a1fad}.

All $15$ core definitions match \texttt{PaperLib} and \texttt{formal-papers-2024}~\cite{formalpapers2024} verbatim (using Mathlib's \texttt{SimpleGraph.pathGraph}):
{\small\begin{itemize}\setlength{\topsep}{2pt}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\raggedright
\item \emph{Product and zero forcing:} \texttt{tensorProd}, \texttt{ZeroForces}, \texttt{zeroForcingStep}, \texttt{zeroForcingClosure}, \texttt{IsZeroForcingSet}, \texttt{zeroForcingNumber}.
\item \emph{Leaky forcing, forts, and target:} \texttt{LeakyForces}, \texttt{leakyForcingStep}, \texttt{leakyForcingClosure}, \texttt{IsLeakyForcingSet}, \texttt{leakyForcingNumber}, \texttt{leakyFortBoundary}, \texttt{IsLeakyFort}, \texttt{IsLeakyResilient}, and \texttt{CompleteTensorPathNotTwoResilientConjecture}.
\end{itemize}}
The companion check file \texttt{Proofs/Check/TensorPathLeakyForcing.lean} runs \texttt{\#print axioms} on all $16$ exported declarations listed in Table~\ref{tab:lean}; every declaration depends strictly on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}.

\begin{table}[htbp]
\centering
\caption{Paper-to-Lean correspondence in namespace {\small\texttt{TensorPathLeakyForcing}} ($16$ declarations checked in {\small\texttt{Proofs/Check/TensorPathLeakyForcing.lean}}).}
\label{tab:lean}
{\scriptsize
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{11.2cm}@{}}
\toprule
Paper result & Lean~4 declaration(s) \\
\midrule
Lemma~\ref{lem:duality} & \texttt{isLeakyForcingSet\_iff\_inter\_isLeakyFort}\newline \texttt{zeroForcingNumber\_eq\_leakyForcingNumber\_zero} \\
Proposition~\ref{prop:fibers} & \texttt{ncard\_uncolored\_fiber\_le\_two}\newline \texttt{ncard\_uncolored\_end\_col\_le\_one} \\
Proposition~\ref{prop:z0} & \texttt{zeroForcingNumber\_complete\_two\_tensor\_path}\newline \texttt{zeroForcingNumber\_complete\_tensor\_path\_even}\newline \texttt{zeroForcingNumber\_complete\_tensor\_path\_odd} \\
Prop.~\ref{prop:lower}(a), Thm.~\ref{thm:main}(a) & \texttt{leakyForcingNumber\_two\_complete\_two\_tensor\_path} \\
Prop.~\ref{prop:lower}(b), Prop.~\ref{prop:n3} & \texttt{leakyForcingNumber\_two\_complete\_three\_tensor\_path}\newline \texttt{leakyForcingNumber\_three\_complete\_three\_tensor\_path} \\
Prop.~\ref{prop:lower}(c)--(d), Prop.~\ref{prop:n4} & \texttt{leakyForcingNumber\_two\_complete\_tensor\_path\_even}\newline \texttt{leakyForcingNumber\_two\_complete\_tensor\_path\_odd} \\
Theorem~\ref{thm:main}(a) & \texttt{leakyForcingNumber\_two\_complete\_tensor\_path\_exact} \\
Theorem~\ref{thm:main}(b) & \texttt{not\_isLeakyResilient\_two\_complete\_tensor\_path}\newline \texttt{completeTensorPathNotTwoResilientConjecture\_true} \\
Theorem~\ref{thm:main}(c) & \texttt{isLeakyResilient\_two\_complete\_tensor\_path\_of\_le\_one} \\
\bottomrule
\end{tabular}
}
\end{table}

\section*{Acknowledgments}
This note and its Lean~4 formalization were generated primarily with AI systems (Claude, Gemini, and other AI models) under the supervision of Yufeng Liu, who assumes responsibility for verification and release; no human author is claimed. We thank the maintainers of Lean~4, Mathlib, and \texttt{google-deepmind/formal-papers-2024} for making formal statements openly accessible.

\end{document}